\documentclass[11pt]{article}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\oddm}{\mathsf{O}}
\newcommand{\distm}{\mathsf{D}}
\newcommand{\Prob}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\ind}{\mathbf{1}}
\DeclareMathOperator{\Var}{Var}

\title{The quadratic threshold for hook length bias\\
in odd and distinct partitions}
\author{Yiheng Fang\thanks{New York University. ORCID: 0009-0002-0607-1355.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Let \(A_h(n)\) and \(B_h(n)\) count the cells of hook length \(h\) in
all partitions of \(n\) into odd and into distinct parts, respectively.
For each fixed \(h\ge2\), the inequality \(A_h(n)>B_h(n)\) holds for
all sufficiently large \(n\). We prove that the last integer \(n\) for
which \(A_h(n)<B_h(n)\) is asymptotic to
\(\pi^2 h^2/(12\log^2\rho)\), where \(\rho\) is the positive root of
\(\rho^3+2\rho^2+2\rho-1=0\). We obtain explicit asymptotic formulas
for both mean hook counts, uniformly as \(h,n\to\infty\) with
\(h/\sqrt n\) bounded. The proof encodes the hooks in a column by a
binary word. Deleting a single part gives a two-state recurrence
under conditioning on the size of the partition. Its contraction
yields uniformity even when \(h/\sqrt n\) tends to zero.
\end{abstract}


\section{Introduction}

A partition of \(n\) is a weakly decreasing sequence of positive
integers with sum \(n\). Its diagram has one left-justified row of
cells for each part, with the longest rows at the top. The hook of a
cell consists of the cell itself, the cells to its right in the same
row and the cells below it in the same column. Its length is the
number of cells in the hook.

Write \(A_h(n)\) for the total number of cells of hook length \(h\)
among partitions of \(n\) into odd parts, and \(B_h(n)\) for the
corresponding total among partitions into distinct parts. Euler's
identity
\begin{equation}\label{eq:euler}
 P(q):=\prod_{k\ge1}(1+q^k)
 =\prod_{k\ge1}\frac{1-q^{2k}}{1-q^k}
 =\prod_{\substack{k\ge1\\ k\ \mathrm{odd}}}(1-q^k)^{-1}
 =\sum_{n\ge0}p(n)q^n
\end{equation}
shows that \(p(n)\) counts the partitions of \(n\) in either class.
Consequently
\[
 \sum_{h\ge1}A_h(n)=np(n)=\sum_{h\ge1}B_h(n).
\]
The two classes have the same total number of cells, yet for every
fixed \(h\ge2\) the odd partitions eventually contribute more cells
of hook length \(h\). How large must \(n\) be for this bias to persist
at a given hook length?

Ballantine, Burson, Craig, Folsom and Wen \cite{BBCFW} established
the eventual bias for \(h=2,3\) and raised the question of what
happens when the hook length grows with \(n\)
\cite[\S 7.1]{BBCFW}. Craig, Dawsey and Han
\cite[Theorems 1.2 and 1.4--1.6]{CDH} obtained asymptotic formulas
for the two counts at fixed \(h\). In particular, they proved that
\begin{equation}\label{eq:iterated}
 \gamma_h:=\lim_{n\to\infty}\frac{A_h(n)}{B_h(n)}>1
 \quad(h\ge2),\qquad
 \lim_{h\to\infty}\gamma_h=\frac{\log 4}{\log 3}.
\end{equation}
They also reported a computational estimate of approximately
\(0.6h^2\) for the threshold \cite[Remark 1.3]{CDH}.

We take the threshold to be the least nonnegative integer beyond
which \(A_h(n)\ge B_h(n)\) always holds. Thus a tie does not count
as a reversal.

\begin{theorem}\label{thm:threshold}
For every integer \(h\ge2\), the maximum
\[
 N_h=\max\bigl(\{n\ge1:A_h(n)<B_h(n)\}\cup\{0\}\bigr)
\]
exists. As \(h\to\infty\),
\[
 N_h\sim Ch^2,\qquad
 C=\frac{\pi^2}{12\log^2\rho}\approx 0.7594052004613,
\]
where \(\rho\) is the unique positive root of
\(\rho^3+2\rho^2+2\rho-1=0\).
\end{theorem}

The constant comes from the intersection of two limiting curves.
Set
\begin{equation}\label{eq:scale}
 t=\frac{\pi}{\sqrt{12n}},\qquad s=th,\qquad z=e^{-s},
\end{equation}
and for \(s\ge0\) define
\begin{equation}\label{eq:profiles}
 I_{\oddm}(s)=\log(1+z),\qquad
 I_{\distm}(s)=\frac12\log\left(\frac{1+2z+\sqrt{1+8z}}{2}\right).
\end{equation}

\begin{theorem}\label{thm:profiles}
For every fixed \(S>0\), uniformly as \(n,h\to\infty\) with
\(th\le S\), we have
\begin{equation}\label{eq:limits}
 \frac{t A_h(n)}{p(n)}=I_{\oddm}(th)+o(1),\qquad
 \frac{t B_h(n)}{p(n)}=I_{\distm}(th)+o(1).
\end{equation}
More precisely, for every \(\varepsilon>0\) there is an
\(M=M(S,\varepsilon)\) such that both errors have absolute value
less than \(\varepsilon\) whenever \(\min(n,h)\ge M\) and \(th\le S\).
\end{theorem}

In particular, if \(h\to\infty\) and \(h=o(\sqrt n)\), then
\(A_h(n)/B_h(n)\to\log 4/\log 3\). This gives a simultaneous
limit in the regime corresponding to \eqref{eq:iterated}. Uniformity
at this endpoint also controls the sign for all \(n\) arbitrarily
large compared with \(h^2\).

\begin{proof}[Proof of Theorem~\ref{thm:threshold} assuming Theorem~\ref{thm:profiles}]
Finiteness follows from \eqref{eq:iterated}. Proposition~\ref{prop:fixed}
in Section~\ref{sec:fixed} gives an independent proof. Put
\(\Delta(s)=I_{\oddm}(s)-I_{\distm}(s)\).
By \eqref{eq:profiles}, the sign of \(\Delta(s)\) is the sign of
\(1+2z+2z^2-\sqrt{1+8z}\). Both terms in this difference are positive,
and
\[
 (1+2z+2z^2)^2-(1+8z)=4z(z^3+2z^2+2z-1).
\]
The cubic is strictly increasing on \([0,\infty)\) and changes sign
between \(0\) and \(1\). Hence, with \(s_*=-\log\rho\),
\[
 \Delta(s)>0\quad(0\le s<s_*),\qquad
 \Delta(s)<0\quad(s>s_*).
\]

Fix \(0<\varepsilon<C\). At
\(n_-(h)=\lfloor(C-\varepsilon)h^2\rfloor\) we have
\[
 th\longrightarrow\frac{\pi}{\sqrt{12(C-\varepsilon)}}>s_*.
\]
By Theorem~\ref{thm:profiles} and continuity, \(A_h(n_-(h))<B_h(n_-(h))\)
for all sufficiently large \(h\). Thus \(N_h\ge n_-(h)\).

For every \(n\ge(C+\varepsilon)h^2\) we have
\[
 0\le th\le\frac{\pi}{\sqrt{12(C+\varepsilon)}}<s_*.
\]
The minimum of \(\Delta\) on this closed interval is strictly positive.
The uniform estimates in \eqref{eq:limits} therefore give
\(A_h(n)>B_h(n)\) simultaneously for every such \(n\) once \(h\)
is sufficiently large. It follows that \(N_h<(C+\varepsilon)h^2\).
Divide the bounds by \(h^2\) and let \(\varepsilon\downarrow0\).
\end{proof}

\subsection*{Outline of the proof of Theorem~\ref{thm:profiles}}
The hook lengths in a column form a strictly increasing sequence
when read from bottom to top. We record their positions by ones in
a binary word, with a zero separating successive possible row
lengths. To read the \(h\)th symbol we need two pieces of information.
The first is the current row length, which concentrates after
rescaling. The second is whether the next symbol can be a one.
This depends on a two-state process whose initial state can affect
the answer for bounded \(h\).

We start with independent part multiplicities and condition on their
weighted sum being \(n\), following the probabilistic approach to
random partitions of Fristedt \cite{Fristedt}. Deleting a part changes
this sum. Section~\ref{sec:size} bounds the resulting change in
probability by using an interval of part sizes disjoint from those
read so far. Section~\ref{sec:column} applies the bound at a single
symbol. In Section~\ref{sec:location} we show that the recurrence for
the state probabilities contracts, so the errors from conditioning
remain small through all \(h\) steps. Section~\ref{sec:sum} sums the
column probabilities and evaluates the resulting integrals.

\section{Conditioning on the size}\label{sec:size}

For the moment let \(t>0\) be arbitrary and set \(q=e^{-t}\).
Use \(\oddm\) and \(\distm\) to denote the odd and distinct models.
In either model give each partition \(\lambda\) in the corresponding
class probability \(q^{|\lambda|}/P(q)\), where \(|\lambda|\) is its
size. We write \(\Prob,\E\) for probability and expectation,
suppressing the model and \(t\). By \eqref{eq:euler}, the multiplicities
\(M_k\) of the parts \(k\) are independent. In model \(\oddm\),
\(M_k=0\) for even \(k\), and
\[
 \Prob(M_k=m)=(1-q^k)q^{km}\qquad(k\ \text{odd},\ m\ge0).
\]
In model \(\distm\), \(M_k\) is Bernoulli with parameter
\(q^k/(1+q^k)\). The size \(T=\sum_{k\ge1} kM_k\) has the same law
in both models, with
\[
 \Prob(T=n)=\frac{p(n)q^n}{P(q)}.
\]
We write \(\Prob_n,\E_n\) for probability and expectation conditional
on \(T=n\). This gives the uniform distribution at size \(n\).

\subsection{Smoothing by an interval of part sizes}

We use only odd indices in the next lemma so that the same estimate
applies to both models. Their spacing requires some care near the
endpoints of the Fourier interval.

\begin{lemma}\label{lem:smooth}
Fix \(0<a<b<\infty\) and put
\[
 J=\{k\ge1:k\ \text{odd},\ a\le tk\le b\},\qquad
 U=\sum_{k\in J} kM_k,\qquad m_U(\ell)=\Prob(U=\ell).
\]
There is a constant \(K=K(a,b)\) such that, for all sufficiently small
\(t\) and every \(d\in\mathbb Z\), in both models
\begin{equation}\label{eq:smooth}
 \sup_{\ell\in\mathbb Z}m_U(\ell)\le Kt^{3/2},\qquad
 \sup_{\ell\in\mathbb Z}|m_U(\ell+d)-m_U(\ell)|\le K|d|t^3.
\end{equation}
\end{lemma}

\begin{proof}
Write \(\phi_U(\theta)=\E e^{i\theta U}\). At frequency \(v\), the
squared modulus of the characteristic function of a Bernoulli
variable of parameter \(p\) is \(1-4p(1-p)\sin^2(v/2)\). For the
geometric law with masses \((1-r)r^m\) it is
\((1+4r\sin^2(v/2)/(1-r)^2)^{-1}\). The parameters on \(J\) stay
in compact subintervals of \((0,1)\). Independence thus gives
\[
 |\phi_U(\theta)|\le
 \exp\left(-c\sum_{k\in J}\sin^2(k\theta/2)\right)
\]
for some \(c>0\). We claim that there are constants \(c_1,\eta>0\)
such that
\begin{equation}\label{eq:fourier}
 |\phi_U(\theta)|\le
 \begin{cases}
  \exp(-c_1\theta^2/t^3),&|\theta|\le\eta t,\\
  \exp(-c_1/t),&\eta t\le|\theta|\le\pi.
 \end{cases}
\end{equation}

Choose \(b\eta\le\pi/2\). For \(|\theta|\le\eta t\), each sine
square is at least \(k^2\theta^2/\pi^2\), and
\(|J|=(b-a)/(2t)+O(1)\). For \(\pi-|\theta|\le\eta t\), oddness
turns the same square into
\(\cos^2(k(\pi-|\theta|)/2)\ge1/2\).

Let \(w=\min(|\theta|,\pi-|\theta|)\). When \(w\ge Lt\), summing
the geometric progression with ratio \(e^{2i\theta}\) gives
\[
 \left|\sum_{k\in J}e^{ik\theta}\right|
 \le\frac{1}{|\sin\theta|}\le\frac{\pi}{2Lt}.
\]
Fix \(L>\eta\) large enough that the last bound is at most
\(|J|/2\) for small \(t\). Taking real parts shows that the sum of
sine squares is at least \(|J|/4\). It remains to consider
\(\eta t\le w\le Lt\). With \(v=w/t\), the sum of sine squares
multiplied by \(t\) differs by \(O(t)\) from
\[
 \frac12\int_a^b\sin^2(uv/2)\,du
 \quad\text{or}\quad
 \frac12\int_a^b\cos^2(uv/2)\,du,
\]
according as \(|\theta|\) is closer to \(0\) or to \(\pi\).
The mesh is \(2t\), and the derivatives in \(u\) are bounded
uniformly for \(\eta\le v\le L\). Both integrals are continuous
and strictly positive throughout this compact interval. This proves
\eqref{eq:fourier}.

Fourier inversion yields
\[
 m_U(\ell)=\frac{1}{2\pi}\int_{-\pi}^{\pi}
           e^{-i\ell\theta}\phi_U(\theta)\,d\theta.
\]
By \eqref{eq:fourier} the integrals of \(|\phi_U(\theta)|\) and
\(|\theta\phi_U(\theta)|\) are \(O(t^{3/2})\) and \(O(t^3)\),
respectively. The second estimate in \eqref{eq:smooth} follows
using \(|e^{-id\theta}-1|\le |d\theta|\).
\end{proof}

\subsection{The mass at the conditioning point}

\begin{lemma}\label{lem:mass}
With \(t=\pi/\sqrt{12n}\), in either model
\[
 \Prob(T=n)\sim\frac{t^{3/2}}{\sqrt{2\pi V}},\qquad
 V=\int_0^\infty \frac{u^2 e^u}{(1+e^u)^2}\,du.
\]
\end{lemma}

\begin{proof}
It suffices to work in model \(\distm\). Put \(p_k=(1+e^{tk})^{-1}\)
and \(\mu=\E T\). The first two moments satisfy
\begin{equation}\label{eq:moments}
 \mu=\frac{\pi^2}{12t^2}+O(t^{-1}),\qquad
 t^3\Var T\longrightarrow V\in(0,\infty).
\end{equation}
Indeed, for \(f(u)=u/(e^u+1)\) and for the integrand defining \(V\),
integration over each mesh interval gives
\[
 \left|t\sum_{k\ge1}f(tk)-\int_0^\infty f(u)\,du\right|
 \le t\int_0^\infty |f'(u)|\,du.
\]
For the first function, expansion in exponentials gives the integral
\(\sum_{m\ge1}(-1)^{m-1}/m^2=\pi^2/12\) by Euler's evaluation of
\(\zeta(2)\). Termwise integration is justified by absolute
summability of the integrals.

For fixed \(v\in\mathbb R\), put \(\theta=t^{3/2}v\) and
\(X_k=k(M_k-p_k)\). We have
\[
 \sum_k\E|X_k|^3\le2\sum_k k^3e^{-tk}=O(t^{-4}),\qquad
 \sup_k\E X_k^2\le\sup_k k^2e^{-tk}=O(t^{-2}).
\]
Taylor expansion gives
\[
 \E e^{i\theta X_k}=1-\tfrac12\theta^2\E X_k^2+R_k,\qquad
 \sum_k|R_k|=O_v(t^{1/2}).
\]
The deviations of these factors from \(1\) have bounded sum of
absolute values and maximum tending to zero. The sum of their
squared moduli is therefore \(o(1)\). Expanding the logarithm of
the product and using \eqref{eq:moments} gives
\(\E e^{i\theta(T-\mu)}\to e^{-Vv^2/2}\). The same limit holds
with \(\mu\) replaced by \(n\), since \(t^{3/2}(\mu-n)=O(t^{1/2})\).

By independence, \eqref{eq:fourier} with \(a=1,b=2\) also bounds
the modulus of the characteristic function of \(T\). In Fourier
inversion for \(\Prob(T=n)\), the range \(|\theta|>\eta t\)
contributes \(o(t^{3/2})\). In the remaining range substitute
\(\theta=t^{3/2}v\). The integrand, extended by zero outside that
range, is bounded in modulus by \(e^{-c_1 v^2}\). Dominated
convergence gives
\[
 t^{-3/2}\Prob(T=n)\longrightarrow
 \frac{1}{2\pi}\int_{\mathbb R}e^{-Vv^2/2}\,dv
 =\frac{1}{\sqrt{2\pi V}}.\qedhere
\]
\end{proof}

We now fix \(t\) as in \eqref{eq:scale}. The following consequence
will allow us to shift the total size by one part while retaining
a factor of the probability of the event being studied.

\begin{corollary}\label{cor:condition}
Let \(J\) be as in Lemma~\ref{lem:smooth}. If \(X\ge0\) is an
integrable function of the multiplicities with indices outside \(J\),
then for all large \(n\) and all \(d\in\mathbb Z\),
\begin{align}
 \E_n X&\le K'\E X,\label{eq:transfer}\\
 \frac{\big|\E[X\ind_{\{T=n-d\}}]-\E[X\ind_{\{T=n\}}]\big|}
      {\Prob(T=n)}
 &\le K'|d|t^{3/2}\E X,\label{eq:shift}
\end{align}
where \(K'\) depends only on \(a,b\).
\end{corollary}

\begin{proof}
For each integer \(\ell\), independence gives
\[
 \E[X\ind_{\{T=\ell\}}]=\E\big[X m_U(\ell-(T-U))\big].
\]
Apply the two bounds in \eqref{eq:smooth} and divide by the mass
estimated in Lemma~\ref{lem:mass}.
\end{proof}

\section{Reading a column one symbol at a time}\label{sec:column}

Fix a column \(j\ge1\). Form the infinite binary word
\begin{equation}\label{eq:word}
 1^{M_j}0\,1^{M_{j+1}}0\,1^{M_{j+2}}0\,\cdots,
\end{equation}
where \(1^m\) denotes \(m\) copies of the symbol \(1\). Call
\(1^{M_k}0\) block \(k\), and write
\[
 L_k=k-j+\sum_{i=j}^{k-1}M_i\qquad(k\ge j)
\]
for the number of symbols preceding it. Number the symbols starting
at \(1\). The ones in block \(k\) occupy positions
\(L_k+1,\ldots,L_k+M_k\). These are exactly the hook lengths in
column \(j\) in the rows of length \(k\), read from the lowest such
row upwards. Indeed, the arm has length \(k-j\), the shorter rows
meeting the column contribute \(\sum_{i=j}^{k-1}M_i\) to the leg,
and the number of equal rows below ranges from \(0\) to \(M_k-1\).

Let \(H_r\) indicate that symbol \(r+1\) is a one, and put
\(u_r(j)=\E_n H_r\) for \(r\ge0\). There is at most one hook of any
given length in a column. Summing over the columns gives
\begin{equation}\label{eq:counts}
 \frac{A_h(n)}{p(n)}=\sum_{j\ge1}u_{h-1}^{\oddm}(j),\qquad
 \frac{B_h(n)}{p(n)}=\sum_{j\ge1}u_{h-1}^{\distm}(j).
\end{equation}
We suppress \(j\) and the model when they are clear.

After \(r\) symbols have been read, the next symbol belongs to the
unique block \(K_r\) satisfying
\[
 L_{K_r}\le r<L_{K_r+1},\qquad j\le K_r\le j+r.
\]
We also record an indicator \(F_r\) of whether the current state
allows a one. In model \(\oddm\) set \(F_r=\ind_{\{K_r\ \mathrm{odd}\}}\).
A one leaves the block unchanged, and a zero advances the index by
one. Every even block consists of a single zero. In model \(\distm\)
set \(F_r=\ind_{\{r=L_{K_r}\}}\). A one forces the following symbol
to be zero, and each zero brings us to the start of a new block.
Thus \(H_r\le F_r\), and the exact state equations are
\begin{equation}\label{eq:states}
 \begin{aligned}
 \oddm:\quad &F_0=\ind_{\{j\ \mathrm{odd}\}}, &F_{r+1}&=1-F_r+H_r,\\
 \distm:\quad &F_0=1, &F_{r+1}&=1-H_r.
 \end{aligned}
\end{equation}

Define
\[
 b_{\oddm}(y)=e^{-y},\qquad
 b_{\distm}(y)=\frac{e^{-y}}{1+e^{-y}}.
\]
We write \(b\) for the function associated with the model in use.

\begin{lemma}\label{lem:step}
For all \(j\ge1\) and \(r\ge0\),
\begin{equation}\label{eq:uncond}
 \E H_r=\E[F_r b(tK_r)]\le e^{-tj}.
\end{equation}
Fix \(0<\delta<R\) and \(S>0\). Uniformly for
\(\delta\le tj\le R\) and \(0\le tr\le S\),
\begin{equation}\label{eq:step}
 u_r=\E_n[F_r b(tK_r)]+O_{\delta,R,S}(\sqrt t).
\end{equation}
\end{lemma}

\begin{proof}
For \(j\le k\le j+r\), let
\[
 E_k=\{K_r=k,\ F_r=1\},\qquad Y_k=E_k\cap\{H_r=1\}.
\]
In model \(\oddm\), discard even \(k\), for which \(E_k\) is empty.
For odd \(k\) the relation \(L_{k+1}=L_k+M_k+1\) gives
\[
 E_k=\{0\le r-L_k\le M_k\},\qquad
 Y_k=\{0\le r-L_k<M_k\}.
\]
Deleting one part \(k\) maps \(Y_k\) bijectively onto \(E_k\).
Indeed, \(L_k\) is unchanged, and increasing \(M_k\) by one is
the inverse. Repeated parts give a single image because the map
acts on multiplicities.

In model \(\distm\) we have \(E_k=\{L_k=r\}\) and
\(Y_k=E_k\cap\{M_k=1\}\). Deleting the part \(k\) now maps
\(Y_k\) bijectively onto \(E_k\setminus Y_k\), the subset of \(E_k\)
on which \(M_k=0\).

Write \(G_k\) for the image in the respective model. The change in
weight gives the identities
\begin{equation}\label{eq:deletion}
 \Prob(Y_k)=q^k\Prob(G_k),\qquad
 \Prob(Y_k,T=n)=q^k\Prob(G_k,T=n-k).
\end{equation}
The first gives \(\Prob(Y_k)=b(tk)\Prob(E_k)\) in both cases.
Summing and using \(K_r\ge j\) proves \eqref{eq:uncond}.

For the conditional estimate use the interval \(J\) of
Lemma~\ref{lem:smooth} with endpoints \(R+S+2\) and \(R+S+3\).
The events \(G_k\) depend only on indices at most \(j+r\), hence
outside \(J\). In the second identity of \eqref{eq:deletion}, apply
the shift estimate \eqref{eq:shift} of Corollary~\ref{cor:condition}
with \(X=\ind_{G_k}\) and \(d=k\). Since
\(tk\le R+S\) and \(G_k\subseteq E_k\), this yields
\[
 \Prob_n(Y_k)=q^k\Prob_n(G_k)
      +O_{\delta,R,S}\big(\sqrt t\,\Prob(E_k)\big).
\]
In model \(\oddm\) the main term is \(q^k\Prob_n(E_k)\).
In model \(\distm\) move \(q^k\Prob_n(Y_k)\) to the left and divide
by \(1+q^k\). The resulting estimate in both cases is
\[
 \Prob_n(Y_k)=b(tk)\Prob_n(E_k)
       +O_{\delta,R,S}\big(\sqrt t\,\Prob(E_k)\big).
\]
The events \(E_k\) are disjoint, so the sum of the errors is
\(O_{\delta,R,S}(\sqrt t)\), independently of the number of
possible \(k\). Since the \(Y_k\) partition \(\{H_r=1\}\), this
proves \eqref{eq:step}.
\end{proof}

\section{Block location and state probabilities}\label{sec:location}

Each block contributes one zero and \(M_k\) ones. At scaled index
\(y>0\), the mean number of symbols per index, averaged over both
parities, is described by
\begin{equation}\label{eq:d}
 d_{\oddm}(y)=1+\frac{1}{2(e^y-1)},\qquad
 d_{\distm}(y)=1+\frac{1}{e^y+1}.
\end{equation}
For the appropriate \(d\), put \(D_x(y)=\int_x^y d(w)\,dw\) for
\(y\ge x>0\), and define \(Y(x,v)\) by
\begin{equation}\label{eq:inverse}
 D_x(Y(x,v))=v,\qquad v\ge0.
\end{equation}
Since \(d\ge1\), this defines a unique value in \([x,x+v]\) which
is \(1\)-Lipschitz in \(v\). Writing \(Y\) in terms of a strictly
increasing primitive of \(d\) shows joint continuity in \(x,v\).

\begin{lemma}\label{lem:location}
For \(0<\delta<R\) and \(S>0\), uniformly for
\(x=tj\in[\delta,R]\) and \(0\le tr\le S\),
\[
 \E_n|tK_r-Y(x,tr)|=O_{\delta,R,S}(\sqrt t).
\]
\end{lemma}

\begin{proof}
For \(j\le k\le j+r+1\) the unconditioned means satisfy
\begin{equation}\label{eq:meanL}
 t\E L_k=D_x(tk)+O_{\delta,R,S}(t).
\end{equation}
The term \(t(k-j)\) integrates the constant \(1\) in \eqref{eq:d}.
For model \(\distm\) the rest is a left Riemann sum for
\(1/(e^w+1)\) with mesh \(t\). For model \(\oddm\) it is half a
Riemann sum for \(1/(e^w-1)\) with mesh \(2t\), taken at the odd
indices in \([j,k)\). The endpoints shift by at most \(2t\), and
if this sum is empty then \(t(k-j)\le t\). Both integrands and their
derivatives are bounded on \([\delta,R+S+3]\), giving the asserted
uniform error.

Let \(Z_k=t(L_k-\E L_k)\) and \(m=j+r+1\). The increments
\(t(M_i-\E M_i)\), \(j\le i<m\), are independent and centered
under \(\Prob\). Their total variance is \(O_{\delta,R,S}(t)\)
because each \(M_i\) has bounded variance here. For \(\lambda>0\),
\[
 \Prob\left(\max_{j\le k\le m}|Z_k|\ge\lambda\right)
 \le\frac{\E Z_m^2}{\lambda^2}.
\]
Indeed, split the event according to the first \(k\) for which
\(|Z_k|\ge\lambda\). On each such event the remaining increments
are independent of the past and have mean zero, so the contribution
to \(\E Z_m^2\) is at least \(\lambda^2\) times the probability of
the event. Integrating the smaller of \(1\) and this bound gives
\(\E\max_{j\le k\le m}|Z_k|\le2(\E Z_m^2)^{1/2}\).

This maximum involves only indices through \(j+r\). Hence
\eqref{eq:transfer}, with the interval used in Lemma~\ref{lem:step},
and \eqref{eq:meanL} give
\[
 W=\max_{j\le k\le m}|tL_k-D_x(tk)|,\qquad
 \E_n W=O_{\delta,R,S}(\sqrt t).
\]
Since \(tL_{K_r}\le tr<tL_{K_r+1}\), we have
\[
 |D_x(tK_r)-tr|\le W+t\sup_{[\delta,R+S+3]}d.
\]
Apply the \(1\)-Lipschitz inverse in \eqref{eq:inverse} and take
conditional expectations.
\end{proof}

The proportion of ones suggested by the mean block length is
\((d-1)/d\). The next proposition shows that this proportion also
governs the probability of a one at a specified position, with an
explicit bound for the dependence on the starting state. Set
\begin{equation}\label{eq:g}
 g_{\oddm}(y)=\frac{1}{2e^y-1},\qquad
 g_{\distm}(y)=\frac{1}{e^y+2}.
\end{equation}
Thus \(g=1-1/d\) in both cases.

\begin{proposition}\label{prop:column}
Fix \(0<\delta<R\) and \(S>0\). For \(tj\in[\delta,R]\) and
\(th\le S\), in either model
\begin{equation}\label{eq:column}
 u_{h-1}(j)=g(Y(tj,th))
       +O_{\delta,R,S}\big(\sqrt t+\kappa^{h-1}\big),
 \qquad
 \kappa=\max\{1-e^{-(R+S)},1/2\}<1.
\end{equation}
\end{proposition}

\begin{proof}
Write \(x=tj\), \(y_r=Y(x,tr)\), \(b_r=b(y_r)\) and
\(f_r=\E_n F_r\). Lemmas~\ref{lem:step} and~\ref{lem:location}
and the bounded derivative of \(b\) give
\begin{equation}\label{eq:uf}
 u_r=b_r f_r+O_{\delta,R,S}(\sqrt t)\qquad(0\le r<h).
\end{equation}
Taking expectations in \eqref{eq:states}, we obtain
\begin{equation}\label{eq:rec}
 f_{r+1}=1-\alpha_r f_r+O_{\delta,R,S}(\sqrt t),\qquad
 \alpha_r=
 \begin{cases}
  1-b_r &\text{in model }\oddm,\\
  b_r &\text{in model }\distm.
 \end{cases}
\end{equation}
Here \(0\le\alpha_r\le\kappa\), since \(y_r\le R+S\). The affine
map \(f\mapsto 1-\alpha_r f\) has fixed point
\(f_r^*=1/(1+\alpha_r)\). As \(|y_{r+1}-y_r|\le t\), we have
\(|f_{r+1}^*-f_r^*|=O_{\delta,R,S}(t)\). Subtracting the fixed
point identity from \eqref{eq:rec} now gives
\[
 |f_{r+1}-f_{r+1}^*|\le
 \kappa|f_r-f_r^*|+K_{\delta,R,S}\sqrt t.
\]
The initial difference is at most \(1\). Iteration yields
\[
 |f_{h-1}-f_{h-1}^*|
 \le\kappa^{h-1}+\frac{K_{\delta,R,S}\sqrt t}{1-\kappa}.
\]
In \eqref{eq:uf}, the product \(b_r f_r^*\) equals
\(b_r/(2-b_r)\) in model \(\oddm\) and \(b_r/(1+b_r)\) in model
\(\distm\), giving precisely \(g(y_r)\). Replacing \(t(h-1)\) by
\(th\) in the second argument of \(Y\) costs \(O_{\delta,R,S}(t)\)
by \eqref{eq:inverse} and \eqref{eq:g}. This proves \eqref{eq:column}.
\end{proof}

\section{Summing the column probabilities}\label{sec:sum}

\begin{proof}[Proof of Theorem~\ref{thm:profiles}]
We first control the columns outside a compact range. For
\(tj>R>2\), the entire word \eqref{eq:word} depends on indices
outside the interval \(J\) with \(a=1,b=2\). Thus
\eqref{eq:transfer} and \eqref{eq:uncond} give
\begin{equation}\label{eq:tail}
 u_{h-1}(j)\le K'e^{-tj},\qquad
 t\sum_{tj>R}u_{h-1}(j)
 \le K'\frac{te^{-R}}{1-e^{-t}}\le 2K'e^{-R}
\end{equation}
for small \(t\), with \(K'\) independent of \(R,h\).
At the other end, \(t\sum_{tj<\delta}u_{h-1}(j)\le\delta\).
The proposed integrand satisfies
\[
 0\le g(Y(x,s))\le e^{-Y(x,s)}\le e^{-x}\qquad(x>0).
\]
Its tails therefore admit the same type of bounds.

On \([\delta,R]\times[0,S]\) the integrand is uniformly continuous,
so its Riemann sums in \(x\) converge uniformly in \(s\). By
Proposition~\ref{prop:column}, the error from replacing each
\(u_{h-1}(j)\) by the integrand in the scaled sum over this range
is \(O_{\delta,R,S}(\sqrt t+\kappa^{h-1})\) in total. First choose
\(\delta\) small and \(R\) large, then let \(n,h\to\infty\). We get
\begin{equation}\label{eq:integral}
 t\sum_{j\ge1}u_{h-1}(j)
 =\int_0^\infty g(Y(x,s))\,dx+o(1),\qquad s=th\le S.
\end{equation}
The two terms in the error bound tend to zero independently as
\(n\) and \(h\) grow. In particular the argument allows \(s\to0\).

It remains to evaluate the integral in each model. Throughout let
\(u=e^x\), \(v=e^{Y(x,s)}\) and \(z=e^{-s}\).

\smallskip
\noindent\textit{Odd parts.}
A primitive of \(d_{\oddm}(x)\) is
\(x+\tfrac12\log(1-e^{-x})\). Thus \eqref{eq:inverse} gives
\[
 v(v-1)=\frac{u(u-1)}{z^2},\qquad
 2v-1=\sqrt{1+4u(u-1)/z^2}.
\]
Putting \(w=1/u\) and \(Q(w)=z^2w^2+4(1-w)\), we obtain
\begin{align*}
 \int_0^\infty g_{\oddm}(Y(x,s))\,dx
 &=\int_0^1\frac{z\,dw}{\sqrt{Q(w)}}\\
 &=\left[-\log\bigl(2-z^2w+z\sqrt{Q(w)}\bigr)\right]_0^1\\
 &=\log(1+z).
\end{align*}
The antiderivative follows by differentiation, and the argument of
the logarithm is positive for \(0\le w\le1\) and \(0<z\le1\).

\smallskip
\noindent\textit{Distinct parts.}
A primitive of \(d_{\distm}(x)\) is \(x-\log(1+e^{-x})\), whence
\[
 \frac{v^2}{v+1}=\frac{u^2}{z(u+1)},\qquad
 \left(1+\frac{2}{v}\right)^2=1+\frac{4z(u+1)}{u^2}.
\]
It follows that
\[
 \frac{1}{v+2}
 =\frac12\left(1-\frac{u}{\sqrt{u^2+4zu+4z}}\right).
\]
Since \(dx=du/u\), this gives
\begin{align*}
 \int_0^\infty g_{\distm}(Y(x,s))\,dx
 &=\frac12\int_1^\infty
    \left(\frac1u-\frac1{\sqrt{u^2+4zu+4z}}\right)\,du\\
 &=\frac12\left[\log u-
     \log\bigl(u+2z+\sqrt{u^2+4zu+4z}\bigr)\right]_1^\infty\\
 &=\frac12\log\left(\frac{1+2z+\sqrt{1+8z}}{2}\right).
\end{align*}
These are the functions in \eqref{eq:profiles}. Substitution into
\eqref{eq:integral} and \eqref{eq:counts} completes the proof.
\end{proof}

\section{The initial state at fixed hook length}\label{sec:fixed}

For fixed \(h\) the contribution of the initial state in
\eqref{eq:rec} can be evaluated explicitly. This gives another
proof of the fixed-hook comparison and limiting ratio of Craig,
Dawsey and Han \cite[Theorems 1.2 and 1.6]{CDH}.

\begin{proposition}\label{prop:fixed}
For every fixed integer \(h\ge1\) we have
\begin{align}
 L_{\oddm,h}
 &:=\lim_{n\to\infty}\frac{tA_h(n)}{p(n)}\notag\\
 &=\int_0^\infty g_{\oddm}(x)
       \left(1-\tfrac12e^{-x}(e^{-x}-1)^{h-1}\right)\,dx,
       \label{eq:fixedO}\\
 L_{\distm,h}
 &:=\lim_{n\to\infty}\frac{tB_h(n)}{p(n)}\notag\\
 &=\int_0^\infty g_{\distm}(x)
       \left(1-(-b_{\distm}(x))^h\right)\,dx.
       \label{eq:fixedD}
\end{align}
For \(h\ge2\) one has \(L_{\oddm,h}>L_{\distm,h}>0\).
\end{proposition}

\begin{proof}
Fix \(0<\delta<R\) with \(R>2\). For all sufficiently large \(n\),
we may take \(S=1\) in \eqref{eq:uf} and \eqref{eq:rec}. On
\(\delta\le x=tj\le R\) we have \(|y_r-x|\le ht\) for \(0\le r<h\).
We may therefore replace \(b_r\) by \(b=b(x)\) and \(\alpha_r\)
by the constant \(\alpha=1-b\) in model \(\oddm\) or \(\alpha=b\)
in model \(\distm\), at a cost of \(O_{\delta,R,h}(t)\) per step.
Subtracting the fixed point \(f^*=1/(1+\alpha)\) at each step gives
\begin{equation}\label{eq:initial}
 u_{h-1}(j)=b\bigl(f^*+(-\alpha)^{h-1}(f_0-f^*)\bigr)
             +O_{\delta,R,h}(\sqrt t).
\end{equation}
Indeed, there are at most \(h\) errors of this order and
\(|\alpha|\le1\).

In model \(\oddm\), sum \eqref{eq:initial} over even and odd \(j\)
separately. Each Riemann sum has mesh \(2t\) and weight \(t\), so
\(f_0\) in the limiting integral is replaced by the average \(1/2\)
of its two values in \eqref{eq:states}. The corresponding value of
\(f_0/f^*-1\) is \(-b/2\). In model \(\distm\), \(f_0=1\) gives
\(f_0/f^*-1=b\). Inserting these values and \(bf^*=g(x)\) into
\eqref{eq:initial} gives the integrals in \eqref{eq:fixedO} and
\eqref{eq:fixedD} over the truncated interval. To pass to all columns in
\eqref{eq:counts}, use the bound \(\delta\) for the scaled sum
over \(tj<\delta\), the estimate \eqref{eq:tail} for \(tj>R\),
and the majorant \(2e^{-x}\) for both integrands.

At \(s=0\) we have \(Y(x,0)=x\), so the integrals of
\(g_{\oddm}\) and \(g_{\distm}\) are \(\log 2\) and
\(\tfrac12\log 3\) by Section~\ref{sec:sum}. For even \(h\ge2\)
the signs of the correction terms give
\[
 L_{\oddm,h}\ge\log 2>\tfrac12\log 3\ge L_{\distm,h}>0.
\]
For odd \(h\ge3\), substitute \(w=e^{-x}\) in the correction to
the first integral to obtain
\[
 \log 2-L_{\oddm,h}
 =\frac12\int_0^1\frac{w(1-w)^{h-1}}{2-w}\,dw
 \le\frac12\int_0^1 w(1-w)^2\,dw=\frac1{24}.
\]
Since \(b_{\distm}(x)\le1/2\), we also have
\[
 0<L_{\distm,h}-\tfrac12\log 3
 \le\frac18\cdot\frac12\log 3<\frac1{12}.
\]
Here \(\log 3<4/3\) follows by bounding \(1/u\) on \([1,3]\)
by its secant line. The two corrections together are less than
\(1/8\), whereas
\[
 \log 2-\tfrac12\log 3=\frac12\int_1^{4/3}\frac{du}{u}>\frac18.
\]
This proves the strict comparison also for odd \(h\ge3\).
\end{proof}

It follows that \(A_h(n)>B_h(n)\) for all sufficiently large \(n\)
at each fixed \(h\ge2\), proving the finiteness assertion in
Theorem~\ref{thm:threshold}. Finally, the factors multiplying
\(g_{\oddm}\) and \(g_{\distm}\) in \eqref{eq:fixedO}
and \eqref{eq:fixedD} tend to \(1\) for every \(x>0\) as
\(h\to\infty\). The common majorant \(2e^{-x}\) is independent of
\(h\). Dominated convergence therefore yields
\[
 \lim_{h\to\infty}\gamma_h
 =\lim_{h\to\infty}\frac{L_{\oddm,h}}{L_{\distm,h}}
 =\frac{\log 2}{\tfrac12\log 3}=\frac{\log 4}{\log 3}.
\]

\bibliographystyle{plain}
\bibliography{refs}

\end{document}